\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Finite Quotients Determine Every Closed Surface Group},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\stmtname}{}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}

\title[Profinite and prosolvable rigidity of surface groups]{Finite Quotients Determine Every Closed Surface Group}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25323544}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/AOMUP.XZNPA}{mathpreprints.org/AOMUP.XZNPA}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that a finitely generated residually finite group with the same finite quotients as the fundamental group of a closed surface is isomorphic to that surface group. We also prove the analogous statement using only finite solvable quotients, assuming residual finite solvability. This resolves both parts of Jaikin-Zapirain's conjecture on the finite and solvable genera of surface groups.

The main structural result uses a single prime. Every finitely generated residually \(p\) group with the pro-\(p\) completion of a closed orientable surface group of genus at least two is finitely presented, has integral cohomological dimension two and has vanishing second \(L^2\)-Betti number. Cyclic covers detect an extra independent relation, and a bound of one on the obstruction to lifting crossed homomorphisms rules out a nonfree factor in the kernel of a virtual character. This removes the dimension and Betti number assumptions from the rigidity theorem of Jaikin-Zapirain and Morales.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_profinite-rigidity-surface-groups/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25323544}{doi:10.5281/zenodo.25323544} (latest \href{https://doi.org/10.5281/zenodo.25323543}{25323543}) $\cdot$ \href{https://github.com/david44hello/paper_profinite-rigidity-surface-groups/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04105}{Hexagon 2612.04105}
\item \textbf{2026-12-18, 15:50 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25388305}{doi:10.5281/zenodo.25388305} $\cdot$ \href{https://github.com/david44hello/paper_profinite-rigidity-surface-groups/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 15:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25453246}{doi:10.5281/zenodo.25453246} $\cdot$ \href{https://github.com/david44hello/paper_profinite-rigidity-surface-groups/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_profinite-rigidity-surface-groups/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 24 of 29 checked statements are proved unconditionally (Theorem~A for the sphere, projective plane, torus, and Klein bottle, finite-p-quotient transfer in~Section~8, the p-chain properties, torsion-free surface-cover abelianizations, and single-prime local indicability from the orientable surface group in~Section~2, the arithmetic orbit-count and Betti-number identities of displays~4 and~10 in~Sections~3 and~7 from their displayed premises, the module-dimension, order, span, relator-range, codimension-one, kernel, and crossed-homomorphism steps of~Lemmas~6.1 and~6.2 in~Section~6, and finite-index ascent of finite presentation in~Section~7), and 5 (local indicability from display~2 in~Section~2, finite presentation from an HNN model and finite-index ascent of cohomological dimension two in~Section~7, and~Theorem~A for negative Euler characteristic and for all closed surfaces in~Section~8) are proved from cited rigidity theorems from~\cite{JZ}~Theorem~1.1 and~\cite{JM}~Theorem~C together with unformalized conclusions of this paper (Theorem~B, display~2 in~Section~2, the HNN model of display~8 and finite cohomological dimension in~Section~7, and the nonorientable double-cover step of~Sections~7 and~8), passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Full~Theorem~A for negative Euler characteristic, Theorem~B, Lemmas~3.1, 4.1, 5.1, 6.1, and~6.2, $L^2$-Betti numbers, Linnell division rings, Novikov inversion, and Bass--Serre theory are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}

\begin{stmt}{Theorem A}
Let \(S\) be the fundamental group of a closed connected surface and let \(G\) be finitely generated. In either of the following cases \(G\) is isomorphic to \(S\).

\begin{itemize}
\tightlist
\item
  The group \(G\) is residually finite and has the same finite quotients as \(S\).
\item
  The group \(G\) is residually finite solvable and has the same finite solvable quotients as \(S\).
\end{itemize}
\end{stmt}

Here residual finite solvability means separation of elements by homomorphisms to finite solvable groups. For surfaces of negative Euler characteristic the two assertions are Conjecture 3 of Jaikin-Zapirain \cite[{p. 2}]{JZ}. Jaikin-Zapirain and Morales \cite[{Theorem C}]{JM} proved the assertions assuming integral cohomological dimension two and vanishing of the second \(L^2\)-Betti number. We establish these two properties without a finite presentation hypothesis. For orientable surfaces we use substantially less quotient data in this step.

\begin{stmt}{Theorem B}
Fix a prime \(p\). Let \(G\) be finitely generated and residually \(p\), and suppose its pro-\(p\) completion is isomorphic to that of the fundamental group of a closed orientable surface of genus \(g\ge2\). Then \(G\) is finitely presented,
\[
\operatorname{cd}_{\mathbb Z}G=2,\qquad
b_2^{(2)}(G)=0. \tag{1}
\]
In fact some normal subgroup of \(p\)-power index admits a finite graph of spaces model with one vertex and one loop, both spaces finite graphs, and both edge injections identifying free factors of the vertex group. Its Euler characteristic is its index times \(2-2g\).
\end{stmt}

Theorem B makes no isomorphism assertion from a single prime. The extra finite solvable quotient information in Theorem A enters through the recognition theorem of \cite{JM}.

There are two effects of the surface relation. The first is visible along large cyclic covers. In the chain matrix of the universal cover an additional row becomes independent beyond the rank detected by abelianization. The second effect is a one-dimensional obstruction to lifting characters to crossed homomorphisms with values in long cyclic permutation modules. We use two independent characters on a putative noncyclic factor to overcome this loss.

\textbf{Methodological credit.} The use of Fox derivatives, opposite Novikov expansions, free generators near the ends of a cyclic cover and a normalizer argument is inspired by Tursunbaev and Ignatev's work on parafree groups \cite[{\S{}\S{}3--4}]{TI}. We give the entire structural argument needed for surface groups. No theorem from that manuscript is used.

\section{Information at one prime}

Until the last section assume the hypotheses of Theorem B and put \(r=2g\). Call a subgroup \(U\) of \(G\) \(p\)-open if it contains a normal subgroup of \(p\)-power index. Such subgroups inherit their full pro-\(p\) topology. Indeed they are subnormal with a chain of steps of index \(p\) by the corresponding fact for finite \(p\)-groups. At each step, intersecting the finitely many conjugates of a normal subgroup of \(p\)-power index in the smaller group gives a normal subgroup of \(p\)-power index in the larger one. In particular \(p\)-openness is transitive.

The completion of \(U\) is thus the corresponding open subgroup of \(\widehat G_p\). It is the pro-\(p\) completion of a subgroup of the same index in the surface group, by density and the same argument. This subgroup is the fundamental group of a finite orientable surface cover. Its first Betti number is \(2+[G:U](r-2)\). Taking maximal abelian pro-\(p\) quotients and using finite generation, we obtain
\[
\dim_{\mathbb Q}H^1(U,\mathbb Q)
=\dim_{\mathbb F_p}H^1(U,\mathbb F_p)
=2+[G:U](r-2). \tag{2}
\]
More precisely \(U^{\mathrm{ab}}\) has that free rank and no \(p\)-torsion. This computes a rational dimension from the full pro-\(p\) abelianization, which sees quotients modulo all \(p^j\).

Take the chain \(G_0=G\) and \(G_{i+1}=G_i^p[G_i,G_i]\). These subgroups are characteristic and of finite \(p\)-power index. The intersection is trivial since the series terminates on finite \(p\)-groups. Equation (2) implies that the kernel of the free abelianization of \(G_i\) is in \(G_{i+1}\), since multiplication by \(p\) is surjective on the finite torsion of the abelianization. Hence this is a witnessing chain for the residually finite rationally solvable property (RFRS) in \cite[{\S{}4.1}]{JZ}. In particular \(G\) is torsion-free and locally indicable. To see this directly, put a nontrivial finitely generated subgroup in the last \(G_i\) containing it and project to the free abelianization of \(G_i\). Its image is nonzero. We will also use Morales' theorem \cite[{Theorem A}]{M} that under these single-prime hypotheses all two-generated subgroups of \(G\) are free.

\section{Cyclic covers and the extra row}

Choose an arbitrary finite generating tuple of length \(l\) for \(G\) and all relators on these generators. Denote its Cayley graph by \(\mathcal C\), with the directed edges given by right multiplication by the generators. A finite edge path gives a signed edge chain, using one orientation per edge. The row of a relator at \(1\) over \(\mathbb Q G\) is its Fox row. We use left group actions and row coordinates, so multiplication on the right is a homomorphism of free left modules.

For a \(p\)-open subgroup \(H\) of index \(d\), identify the edge chains with rows of length \(dl\) over \(\mathbb Q H\) by choosing representatives for \(H\backslash G\). Let \(\chi:H\to\mathbb Z\) be onto and \(\pi:H\to P\) a finite \(p\)-group quotient. Substitute in each entry
\[
h\longmapsto T^{\chi(h)}\rho(\pi(h)), \tag{3}
\]
where \(\rho\) is the left regular representation of \(P\) of degree \(m=|P|\). Consider the system consisting of all finite rational cycles in \(\mathcal C\). In particular this includes all the relator rows based at the chosen representatives. These latter rows span the system over \(\mathbb Q H\), since words representing the identity are relators and a finite cycle is a linear combination of closed paths.

\begin{stmt}{Lemma 3.1}
The rank of this system over \(\mathbb Q(T)\) after (3) is exactly \(dm(l-r+1)\).
\end{stmt}

\begin{proof}
We first compute with a finite permutation module \(\mathbb Q[E]\) for \(H\) on a finite set \(E\) with action through a \(p\)-group. Equivariant one-cochains on \(\mathcal C\) vanishing on all cycles are the kernel of the evaluated system. They integrate from \(1\) to functions on the vertices whose transformation law is
\[
f(hv)=c(h)+h f(v),\qquad f(1)=0,
\]
where \(c\) is a crossed homomorphism. Conversely the differences of any such function supply the cochain. We may specify \(c\) and arbitrary values on the \(d-1\) other representatives. Thus the kernel dimension is
\[
(d-1)|E|+\dim Z^1(H,\mathbb Q[E]).
\]
For an orbit of size \(j\) with stabilizer \(U\), the dimension of coboundaries is \(j-1\). First cohomology has dimension \(b_1(U)\). Indeed one takes the coordinate of a cocycle at the base coset on elements fixing it. For the inverse on cohomology, choose transports \(\gamma_z\) from the base coset to each coset \(z\), taking the identity at the base. A character \(\eta\) of \(U\) gives the cocycle whose coordinate at \(z\) on \(h\) is \(\eta(\gamma_z^{-1}h \gamma_{h^{-1}z})\). The cocycle identity verifies this prescription, and subtracting it from the original cocycle leaves a coboundary given by the coordinates on the chosen transports. By (2), the contribution to the crossed homomorphism dimension is \(j+1+dj(r-2)\). Consequently the full kernel has dimension
\[
d(r-1)|E|+\#(H\backslash E). \tag{4}
\]

Take \(n=p^e\) and \(E=P\times\mathbb Z/n\) with the action by left translation via \((\pi,\chi\bmod n)\). There are at most \(m\) orbits because the projection to the second factor is onto. Over \(\mathbb C\), Fourier decomposition of the cyclic coordinate gives (3) once for each \(T=\zeta\) with \(\zeta^n=1\). If \(b(\zeta)\) is the kernel dimension of the whole system at that specialization then (4) gives
\[
0\le\sum_{\zeta^n=1} b(\zeta)-d(r-1)mn\le m . \tag{5}
\]
All these calculations are in characteristic zero.

There are only \(dlm\) columns, even though the number of rows may be infinite. Choose a nonzero minor of maximal size over \(\mathbb Q(T)\), allowing the empty minor. All larger minors vanish identically, and the chosen minor fails only at finitely many nonzero scalars. Thus \(b(\zeta)\) is the generic nullity apart from a fixed finite set with uniformly bounded contribution. Dividing (5) by \(n\) and sending \(e\) to infinity proves the lemma.
\end{proof}

Apply the lemma to \(H=G\) and the trivial quotient, using any epimorphism to \(\mathbb Z\). Set \(s=l-r+1\). Select \(s\) relators based at \(1\) and \(s\) columns witnessing the rank. Denote the selected generators by \(y\) and the other \(r-1\) generators by \(x\). Write the selected rows as \((V_0\ R_0)\) with \(R_0\) in the \(y\) columns. The square block has invertible image over \(\mathbb Q(T)\). The rank at augmentation would be only \(l-r\). The additional row is essential.

\section{Opposite expansions on a prescribed chain}

For an integral character \(\xi\) of \(H\) let \(\mathcal N_\xi\) be the Novikov ring of rational series on \(H\) having finite support below every bound on \(\xi\). We use only nonzero characters. Multiplying the character by a positive scalar leaves the ring unchanged.

\begin{stmt}{Lemma 4.1}
(For the parafree method compare \cite[{Lemma 3.2}]{TI}.) For some term \(H=G_i\) of the chain in \S{}2 and some epimorphism \(\chi:H\to\mathbb Z\), let \((V\ R)\) be the matrix obtained from the selected rows by restriction of scalars, using the same coset representatives on both sides. Thus we take all \(d=[G:H]\) translates of each selected relator. Then \(R\) is invertible in both \(\mathcal N_{\pm\chi}\), and for every cycle \((v_x,v_y)\) in the Cayley graph
\[
v_x=v_y R^{-1}V \tag{6}
\]
in both expansions. Moreover, each connected component of the \(x\) subgraph in \(H\backslash\mathcal C\) has a loop of nonzero height.
\end{stmt}

\begin{proof}
By \cite[{\S{}4.2}]{JZ} the rational group algebra of the RFRS group \(G\) has a universal division ring of fractions which agrees with the Linnell ring. The dimension of the cokernel of \(R_0\) there is at most the dimension after the division-ring specialization to \(\mathbb Q(T)\) in \S{}3. It is therefore zero.

Apply \cite[{Theorem 5.2}]{K} with \(N=1\) to the two-term complex \(0\to(\mathbb Q G)^s\xrightarrow{\cdot R_0}(\mathbb Q G)^s\to0\) in degrees one and zero. It is finite free and becomes acyclic over the Linnell ring by the preceding paragraph. The proof of that theorem chooses \(H=G_i\) on the fixed witnessing chain \cite[{Definition 4.1}]{K}. Indeed, Theorem 4.13 and Definition 4.7 there place the entries of \(R_0\) and \(R_0^{-1}\) at a common level with a common rich set \(\mathcal U\subset H^1(H,\mathbb R)\) invariant under \(G/H\) and negation, using Lemmas 4.4 and 4.6. The set is open as in the statement of \cite[{Theorem 5.2}]{K}, and its closure contains the restrictions of the characters of \(G\). In the crossed product over \(H\), right multiplication on the coset basis conjugates coefficients by coset representatives and multiplies them by elements of \(H\). Invariance of \(\mathcal U\) therefore puts every entry of both restricted matrices in the same Novikov ring for each chosen character. This explains why we use the invariant set beyond the coefficient statement of \cite[{Proposition 4.2}]{JZ}. The acyclicity argument uses only the square block, with no finite presentation assumption on \(G\).

Let \(\lambda\) be the epimorphism used in selecting the columns in \S{}3. It is nonzero on at least one \(x\) generator. Otherwise applying \(g\mapsto T^{\lambda(g)}\) to the boundary identity on the selected rows gives
\[
R_0(T)(T^{\lambda(y)}-1)_{y}=0.
\]
Invertibility implies that \(\lambda\) is zero on the entire generating set. Thus a positive power of a single \(x\) generator gives a loop at every vertex of the finite cover on which the restricted \(\lambda\) is nonzero. The closure property makes \(\mathcal U\) nonempty. Since \(\mathcal U\) is open, removing the finitely many proper hyperplanes on which one of these loops has height zero still leaves a nonempty open set. Choose a rational character there and scale it by a positive number to an epimorphism \(\chi\).

Finally apply Lemma 3.1 on \(H\) with this \(\chi\) and any finite \(p\)-quotient \(P\). After (3) the block \(R\) is invertible over \(\mathbb Q(T)\), since the positive inverse gives an inverse over \(\mathbb Q((T))\). The selected rows have rank \(sdm\), the full rank. Appending a cycle and eliminating the \(y\) columns proves (6) after substitution. Its Laurent expansions at zero and infinity are precisely the images of the positive and negative series computations. In each expansion the difference in (6) has finite support at any fixed height. By residual \(p\) a finite \(p\)-quotient of \(H\) separates the elements of any one such support, and the regular permutation matrices of distinct group elements are linearly independent. This proves (6) before substitution.
\end{proof}

\section{A free product in the kernel}

Put \(N=\ker\chi\) and take \(t\in H\) with \(\chi(t)=1\). The graph \(N\backslash\mathcal C\) has deck generator \(t\) over \(H\backslash\mathcal C\). Define the height of a vertex \(h a_i\) of \(\mathcal C\) to be \(\chi(h)\) for the chosen representatives \(a_i\) of \(H\backslash G\), including \(1\). An edge has the height of its initial vertex in the chosen orientation. These heights descend to the cyclic cover. Each level there is finite.

\begin{stmt}{Lemma 5.1}
(Compare the tail argument in \cite[{Lemma 4.1}]{TI}.) The group \(N\) is a free product of a finitely generated subgroup and free tails of generators \(z_{j,n}\), with \(1\le j\le d(r-2)\) and \(n\) outside a finite interval in \(\mathbb Z\). On the tails, conjugation by \(t\) shifts \(n\) to \(n+1\) up to conjugations by elements of a fixed finite subset of \(N\).
\end{stmt}

\begin{proof}
For a unit row \(\varepsilon\) in a \(y\) column take a finite truncation \(c\) of \(\varepsilon R^{-1}\) in \(\mathcal N_{-\chi}\) such that \(\varepsilon-cR\) has support at strictly negative heights. This is possible because the entries of \(R\) have bounded height spread. The chain \((-cV,\varepsilon-cR)\) in \(\mathcal C\) has the endpoints of the selected edge as its boundary, with opposite signs. Its support connects the endpoints because the boundary sums to zero in each component. Thus one can replace the edge by a path with the same endpoints using \(x\) edges and \(y\) edges of strictly lower height. Use the empty path for coincident endpoints. The other inverse gives replacements using only strictly higher \(y\) heights. Translation by \(H\) and the finitely many columns give a uniform bound \(b\) on the height changes of the replacement \(y\) edges in either operation.

A based loop in the cyclic cover represents the element of \(N\) at the end of its lift from \(1\). Every element occurs, and replacing edges as above preserves it. Lower all \(y\) edges above \(b\) and raise those below \(-b\), inductively reducing the largest excess. Neither kind of replacement crosses to the other extreme. Thus only finitely many \(y\) edges are needed, together with the \(x\) subgraph.

We describe this subgraph keeping \textbf{all} its components. A component downstairs is a finite cover of the \((r-1)\)-petal rose, say of degree \(d_i\). Its rank is \(1+d_i(r-2)\). Choose one free basis loop of positive height \(l_i\) generating its group of heights, and all the other basis loops of height zero. This is possible by Lemma 4.1 and the Euclidean algorithm implemented by Nielsen moves. Collapse a maximal tree in each component and replace the resulting rose by this based rose. In the cyclic cover this is a deck-equivariant change of graph by homotopy equivalences, with the \(y\) edges carried along at their attaching vertices. Use the tree paths to make the change and its inverse based. The path maps on the old and new \(x\) graphs change heights by a uniformly bounded amount, since there are finitely many paths downstairs.

Choose a lift of each rose vertex and index its translates by \(n\in\mathbb Z\). The positive-height edge runs from \(n\) to \(n+l_i\), giving \(l_i\) disjoint lines, and at each integer there are \(d_i(r-2)\) loop edges. Translation by \(t\) sends level \(n\) to \(n+1\), including when it switches lines. In all there are
\[
\mu=\sum_i d_i(r-2)=d(r-2) \tag{7}
\]
loop edges per level. Join the finitely many lines by a finite tree of \(y\) edges. We obtain a spanning tree and use its paths to base the loop generators \(z_{j,n}\). With a consistent numbering of the loops of each rose, translation by \(t\) acts at every level by \(t z_{j,n}t^{-1}=w_{j,n}z_{j,n+1}w_{j,n}^{-1}\), where \(w_{j,n}\) depends only on the line of the starting vertex. To see this, use a path representing \(t\) to join the basepoint to its translate. The comparison of the translated tree path with the chosen tree path to the new vertex is independent of the terminal level on the line, since paths along the line reduce uniquely between their endpoints. Thus only finitely many conjugators occur, even before restricting to the tails.

The based \(x\) loops and the finitely many needed non-tree \(y\) generators map onto \(N\). Any relation in this generating list gives a cycle upstairs, on returning to the original graph, with \(y\) heights in a fixed bounded interval independent of the relation. Indeed the only additional \(y\) edges are in the finite joining tree, and the deck group of the cover of the cyclic graph used for lifting relations is \(N\), which preserves height. By (6) all nonzero coefficients on \(x\) edges of this cycle have uniformly bounded heights as well. The lower bound follows by adding the lower support bound of the positive series \(R^{-1}V\) to that of the \(y\) coordinates. The upper bound follows from the negative expansion.

These are bounds on chains after cancellation. They persist on passing to the modified graph. Its \(N\)-cover is defined by the epimorphism of the based graph group onto \(N\). The based homotopy equivalences lift to this cover and the original Cayley graph. Returning along the two maps gives homotopic paths relative to endpoints, which have equal edge chains in a graph. Since the lifted path substitutions have bounded height displacement, every relation has zero coefficient on every lift of an outer loop edge, outside one fixed interval.

Let \(B_0\) be the subgroup generated by the remaining finitely many generators. If the free product of \(B_0\) with the free group on the outer letters has a nontrivial kernel in \(N\), choose a reduced relation with the fewest outer letters. There must be at least one. Cyclically reduce, rotate and invert as needed to start with a positive outer letter. Its lifted loop edge must be traversed in reverse to cancel its coefficient. Only the inverse outer letter can do this, since the tree paths avoid loop edges and every \(B_0\)-syllable can be represented using only the middle generators. The spanning tree lifts to a disjoint union of trees, each projecting isomorphically to it. At the common lifted endpoint after the positive traversal and before the reverse traversal, the tree paths back to the base vertex therefore lead to the very same lift of that vertex, by unique path lifting. Thus the intervening word represents the identity in \(N\). If it contains outer letters it is a shorter reduced relation, and otherwise it is trivial in \(B_0\), contradicting reducedness. This proves the free product assertion.
\end{proof}

\section{One lost dimension}

For every \(p\)-open \(U\le G\) and epimorphism \(\nu:U\to\mathbb Z\), let
\[
k=\mathbb F_p,\quad M_e=k[u]/((u-1)^{p^e}),\quad J_e=(u-1)M_e
\]
with \(U\) acting by \(u^{\nu(\cdot)}\), and take \(e\ge1\).

\begin{stmt}{Lemma 6.1}
The image of \(Z^1(U,M_e)\) in \(\operatorname{Hom}(U,k)\) under augmentation has codimension one.
\end{stmt}

\begin{proof}
For either \(M=M_e\) or \(J_e\) the action has finite \(p\)-group image. Crossed homomorphisms are lifts of this action to the semidirect product by \(M\), also a finite \(p\)-group. Hence they can be calculated on the pro-\(p\) completion, or equivalently on the surface group with that completion and the transferred action. Write \(a=2+[G:U](r-2)\).

Use the ordinary orientable surface presentation with \(a\) generators and relator the product of the commutators \(xyx^{-1}y^{-1}\) of consecutive pairs. Since the actions commute, the contribution of each commutator to the value of a crossed homomorphism on the relator is
\[
(1-y)\delta(x)+(x-1)\delta(y).
\]
Each commutator acts trivially on \(M\), so these contributions add. The image of the resulting linear equation on arbitrary assigned generator values is exactly \((u-1)M\). Indeed the actions generate the full cyclic action on \(M_e\) by surjectivity of \(\nu\) and density of the surface group. At least one exponent is prime to \(p\), and the corresponding \(u^j-1\) is \(u-1\) times a unit of \(M_e\). Multiplication by that unit is an automorphism of both \(M_e\) and \(J_e\), and \((u-1)M\) has codimension one in either case. Thus both modules give
\[
\dim_k Z^1(U,M)=(a-1)\dim_k M+1.
\]
The kernel of augmentation on crossed homomorphisms is \(Z^1(U,J_e)\), so the image has dimension \(a-1\). Apply (2).
\end{proof}

\begin{stmt}{Lemma 6.2}
(Compare \cite[{Lemma 4.2}]{TI} for the parafree case.) No noncyclic finitely generated subgroup \(C\le N\) is normalized by an element of \(H\) of nonzero height.
\end{stmt}

\begin{proof}
The closure \(\overline C\) in \(\widehat H_p\) cannot be procyclic. Otherwise \(C\) embeds in an abelian group, hence would be a noncyclic finitely generated torsion-free abelian group. It would contain \(\mathbb Z^2\), contradicting \cite[{Theorem A}]{M}. Thus \(\overline C\) has two independent continuous characters to \(k\). Indeed lifts of a basis of the elementary abelian Frattini quotient generate a finitely generated pro-\(p\) group topologically, as can be checked on finite \(p\)-quotients using maximal subgroups.

Choose an open normal subgroup \(O\) of \(\widehat H_p\) whose intersection with \(\overline C\) lies in both kernels. The characters extend to \(\overline C O\) through its quotient by \(O\). The subgroup \(U=H\cap\overline C O\) is \(p\)-open in \(G\), contains \(C\), and the restriction of \(\operatorname{Hom}(U,k)\) to \(C\) has rank at least two by density. Replace the alleged normalizer by a positive power \(v\) in \(U\). Divide \(\chi|_U\) by the positive generator of its image to obtain a surjective \(\nu\). In particular \(\nu(v)\ne0\) and \(\nu(C)=0\).

For every \(e\), Lemma 6.1 supplies a crossed homomorphism \(\delta_e:U\to M_e\) with augmentation nonzero somewhere on \(C\). Choose \(c_e\in C\) there. The value \(\delta_e(c_e)\) is a unit. The restriction to \(C\) is additive, and its image contains
\[
u^{j\nu(v)}\delta_e(c_e),\quad j\in\mathbb Z,
\]
by conjugating \(c_e\) by powers of \(v\). Since the powers \(1,u,\ldots,u^{p^e-1}\) are a basis, the dimension of their indicated span is the order of \(u^{\nu(v)}\) in the cyclic group of order \(p^e\). This is unbounded as \(e\) increases, while every such image has dimension at most the number of generators of \(C\).
\end{proof}

We finish the freeness argument using the Kurosh subgroup theorem in its Bass--Serre form (compare \cite[{proof of Theorem 1.1}]{TI}). In the free product of Lemma 5.1 decompose the finitely generated middle further into freely indecomposable factors. This terminates by local indicability, since the factors are finitely generated retracts and their positive first Betti numbers add. The conjugacy classes of the noncyclic factors, if any, are permuted by every automorphism of \(N\). Indeed each image fixes a vertex in the free product tree. Otherwise the action with trivial edge stabilizers expresses it as a nontrivial free product or a free group, by lifting a maximal subtree in the quotient graph and using the remaining edges as free generators. Applying the inverse automorphism and using that distinct factor vertices have trivially intersecting stabilizers proves equality with a conjugate factor. A positive power of conjugation by \(t\), corrected by an inner automorphism, would therefore yield a normalizer as in Lemma 6.2. The middle is free.

\section{The finite model and cohomological dimension}

Let \(\beta\) be conjugation by \(t\) on \(N\). Enlarge the free middle by including further levels on both sides, obtaining a free factor \(B\) of finite rank. We can include the finite list of twists in the shifts of Lemma 5.1 and their inverse images under \(\beta\), and the images under both \(\beta\) and \(\beta^{-1}\) of the original middle generators. This is possible since each is a fixed finite word. Take the new interval \([-M,M]\) so large that both boundary levels are beyond these supports. Write \(L_-\) and \(L_+\) for the free groups on the first omitted levels to the left and right, respectively. Then
\[
\beta(B*L_-)=B*L_+ . \tag{8}
\]
Indeed the global shift formula in \S{}5 sends \(B*L_-\) into \(B*L_+\). In reverse, with \(w=w_{j,M}\), it gives \(\beta^{-1}(z_{j,M+1})=\beta^{-1}(w)^{-1}z_{j,M}\beta^{-1}(w)\in B\). The same backward shift on absorbed generators reaches at most the first omitted left level, and \(\beta^{-1}(B_0)\le B\) by construction. Thus \(\beta^{-1}(B*L_+)\subseteq B*L_-\). Each \(L_\pm\) has rank \(\mu\) from (7).

It follows that \(H\) is the HNN extension with vertex \(B*L_+\), edge \(B\), and relation \(tbt^{-1}=\beta(b)\) for \(b\in B\). Both images of \(B\) are free factors by (8). To check the presentation, the cyclic cover of this abstract graph of groups has kernel described by a line of vertex groups amalgamated over consecutive edge groups. Each finite interval maps injectively to \(N\). Beginning with the vertex \(B*L_+\), adjoining the next vertex on the right adds a free basis of the next right level, conjugated by words supported in the levels already reached. Such conjugations can be undone independently. The same holds on the left by (8) with the inverse shift. Induction proves injectivity and the intervals exhaust \(N\). The cyclic quotients also agree.

The graph of spaces with finite roses as vertex and edge spaces and mapping cylinders for the two inclusions is a finite two-dimensional classifying complex for \(H\). In the universal cover the spaces and cylinders over each finite subtree of the corresponding tree form a contractible union, giving asphericity. Its Euler characteristic is
\[
\chi_{\mathrm{top}}(H)=-\mu=d(2-r). \tag{9}
\]
Each \(G_j\) sufficiently far along the chain lies in \(H\) and has the corresponding finite cover. Writing \(b_i\) for the rational Betti numbers, we obtain from (2) and (9)
\[
b_2(G_j)= [G:G_j](2-r)-1+b_1(G_j)=1 . \tag{10}
\]
This includes \(H\) itself, so its integral cohomological dimension is two. By L\"uck's approximation theorem \cite[{Theorem 0.1}]{L} applied to this finite complex and the residual chain, \(b_2^{(2)}(H)=0\).

For completeness we detail the finite-index arguments used to pass to \(G\). Here \(H\) is normal in \(G\) because it is a term of the characteristic chain in \S{}2. Finite presentation ascends from a normal subgroup of finite index by adjoining letters for coset representatives, their finite multiplication table up to subgroup words and their conjugation actions on the generators. These relations reduce each word to a subgroup word times one representative, proving the presentation.

Here is a direct cohomological dimension argument for any torsion-free group \(\Gamma\) containing a subgroup \(\Delta\) of finite index with a finite two-dimensional classifying complex. If \(X\) is its contractible universal cover, take the space of functions \(f:\Gamma\to X\) with \(f(\delta g)=\delta f(g)\) for \(\delta\in \Delta\). This is a finite product of copies of \(X\). The action \((a f)(g)=f(ga)\) permutes factors and acts by deck transformations in each coordinate. The stabilizer of any product cell is finite. Its intersection with the normal core of \(\Delta\) is trivial, since fixing that cell without permuting factors requires fixing a cell in each coordinate by a deck transformation. Torsion freeness makes the action free on cells. The augmented cellular complex gives a free resolution of finite length. One can use locally finite cellular models here, as supplied by the finite graph of spaces construction.

Now if \(n=\operatorname{cd}_{\mathbb Z}\Gamma>2\), take a left module \(M\) with \(H^n(\Gamma,M)\ne0\). The natural surjection
\[
\mathbb Z\Gamma\otimes_{\mathbb Z\Delta} M|_\Delta\longrightarrow M
\]
induces a surjection on degree \(n\) cohomology by the long exact sequence. At finite index induction is coinduction, by the finite coset decomposition, so the source cohomology is \(H^n(\Delta,M|_\Delta)=0\). This last identification follows by adjunction on a free resolution restricted to \(\Delta\). The contradiction and restriction of resolutions give dimension two for \(\Gamma\) if \(\Delta\) has dimension two.

For the \(L^2\) conclusion we use the group form of L\"uck approximation \cite[{Theorem 2.9}]{JM} on \(\Gamma\) itself. The required finiteness property \(\mathrm{FP}_3(\mathbb Q)\) holds as follows. Start with a finite presentation for \(\Gamma\). Over \(\mathbb Z\Delta\) the second homotopy module of its presentation complex is finitely generated by comparison with the finite resolution for \(\Delta\). In detail, the augmented cellular chains through degree two of the universal cover, restricted to \(\Delta\), give a partial resolution by finite free modules. Comparing with the resolution of length two by successive pullbacks of projective surjections shows that the leftmost kernel is stably finitely generated, hence finitely generated. At each pullback the sum of either kernel with the opposite projective is the pullback. Covering this kernel by a finite free module gives the required partial resolution, which can be tensored with \(\mathbb Q\).

Apply these arguments with \(\Gamma=G\), \(\Delta=H\). The subgroups \(G_j\) are normal in \(G\) itself and the indices tend to infinity. Thus (10) also gives \(b_2^{(2)}(G)=0\), proving Theorem B.

\section{Recognition}

We prove Theorem A. Having the same finite quotients, respectively finite solvable quotients, is equivalent for finitely generated groups to isomorphism of the corresponding completions \cite[{\S{}1}]{JZ}. In either setting an open subgroup carries the full corresponding topology. For the solvable case we use this only for subgroups containing a normal subgroup with solvable quotient. Indeed, restricting a normal subgroup with finite solvable quotient to such a normal core and intersecting its finitely many conjugates leaves a subgroup normal in the whole group with finite solvable quotient. This follows from closure under subgroups, products and extensions. Thus corresponding subgroups of index two have isomorphic completions of the relevant kind.

Suppose first that \(S\) is an orientable surface group of genus at least two. By \cite[{Theorem 1.1}]{JZ} the competing group is residually \(p\) for every prime. Taking the maximal pro-\(p\) quotient of either completion gives the hypothesis of Theorem B. Hence \(G\) has integral cohomological dimension two and vanishing second \(L^2\)-Betti number. Since \(\chi(S)<0\), these are exactly the extra hypotheses in \cite[{Theorem C}]{JM}, which gives \(G\simeq S\).

Now let the surface be nonorientable of negative Euler characteristic. Again \(G\) is residually \(p\) for every prime by \cite[{Theorem 1.1}]{JZ}, so it is torsion-free. Take the subgroup \(G^+\) corresponding to the orientable double cover. Apply the structural proof to \(G^+\), obtaining a subgroup \(H\) with a finite two-dimensional classifying complex and cohomological dimension two. Here \(H\) is normal in \(G^+\) and \(G^+\) is normal in \(G\), so finite presentation ascends in two steps. For the dimension and finiteness arguments only finite index of \(H\) in \(G\) is needed. Thus \S{}7 gives \(\operatorname{cd}_{\mathbb Z}G=2\) and \(\mathrm{FP}_3(\mathbb Q)\) for \(G\). The chain in \S{}2 for \(G^+\) is characteristic in \(G^+\), so its terms are normal in \(G\). Their second Betti numbers are eventually one by (10). The same approximation theorem gives \(b_2^{(2)}(G)=0\). The conclusion follows from \cite[{Theorem C}]{JM}, which applies to both orientability types when \(\chi(S)<0\).

The trivial group and the group of order two are determined at once by residual separation. The torus case follows by abelianization and residual separation. For the Klein bottle, take the subgroup corresponding to the torus double cover. It is \(\mathbb Z^2\). We give an elementary argument for this case.

The abelianization of \(G\) is \(\mathbb Z\oplus\mathbb Z/2\) by its finite abelian quotients. Write the index-two abelian subgroup additively as \(A\). Choose a new letter \(t\) for a representative of the nontrivial coset of \(A\). Its conjugation induces an involution \(\sigma\) and \(t^2=a\in A^\sigma\). In rational homology the coinvariants of \(A\) under \(\sigma\) have rank one, since the relation \(2[t]=[a]\) eliminates \([t]\) over \(\mathbb Q\). Thus \(A^\sigma\) is generated by a primitive vector \(v\). Complete it to a basis \(v,w\) and write \(\sigma(w)=-w+cv\), \(a=\kappa v\). In the abelianization the two relations are \(2w=cv\) and \(2[t]=\kappa v\). The greatest common divisor of the two-row minors is \(\gcd(4,2c,2\kappa)\), hence \(c\) or \(\kappa\) is odd.

The completion of the Klein bottle group is torsion-free in both settings. In the presentation \(\langle x,y\mid xyx^{-1}=y^{-1}\rangle\) the discrete group is \(\mathbb Z\rtimes\mathbb Z\) with action by parity, and reduction of the first coordinate modulo any positive integer and the second modulo any even positive integer yields a cofinal family of finite solvable quotients. Indeed \(\langle y^m,x^{2n}\rangle\) is normal for positive \(m,n\) since \(x^2\) is central and \(x\) inverts \(y\). The kernel of any finite quotient contains such a subgroup by taking multiples of the orders of the two images. The resulting \(\widehat{\mathbb Z}\rtimes\widehat{\mathbb Z}\) is torsion-free by projection to the second factor. Hence the embedded group \(G\) is torsion-free as well. If \(c\) were odd then \((1+\sigma)A=A^\sigma\), so multiplying \(t\) by an element of \(A\) could make its square zero in additive notation, a contradiction. Thus \(c\) is even and \(\kappa\) odd. In multiplicative notation put \(w'=wv^{-c/2}\) and \(t'=v^{(1-\kappa)/2}t\). Then \((t')^2=v\) and \(t'\) inverts \(w'\). Since \(v=(t')^2\) and \(v,w'\) generate \(A\), we have \(G=\langle w',t'\rangle\). The resulting map from the Klein bottle group is therefore onto. It is injective since \((w')^i(t')^j=1\) forces \(j\) even and then \(i=j=0\) in the basis of \(A\).\qed

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}